\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.14in]{geometry}
\usepackage{booktabs,enumitem,tikz}
\definecolor{ink}{RGB}{22,65,107}
\definecolor{copper}{RGB}{162,67,28}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A universal Kähler group},pdfauthor={Xuyang Peng}}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.75em}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\B}{\mathbb B}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\cO}{\mathcal O}
\newcommand{\cS}{\mathcal S}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\gp}[3]{(#1,#2)_{#3}}
\newcommand{\sm}{\smallsetminus}
\newcommand{\into}{\hookrightarrow}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\title{\bfseries A universal K\"ahler group}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a smooth complex projective surface whose fundamental group contains
every finitely presented group. This proves Kapovich's subgroup conjecture.
The word problem of this fixed group is complete among computably enumerable
sets, answering a question of Putman. More generally, we realize any group
finitely presented by involutions and relators of length at most three as
a retract of the kernel on fundamental groups of a morphism from a smooth
projective surface onto a compact ball quotient. The generators are meridians
of complex geodesics. To preserve the subgroup when we add all arithmetic
translates of these geodesics, we group their intersections into bounded
clusters. In the component of the original arrangement each successive
cluster is separated from the preceding ones by a bisector that meets
one shared geodesic. This lets us extend the retraction one cluster at
a time. A complete intersection of quadrics with prescribed
stabilizers allows us to fill exactly the required meridian loops.
\end{abstract}

\section{Introduction}\label{sec:intro}

A K\"ahler group is the fundamental group of a connected compact K\"ahler
manifold. By Hodge symmetry its first Betti number is even. This restriction
persists in every finite-index subgroup, since the corresponding finite
cover is again compact K\"ahler. What restrictions does K\"ahler geometry
impose on an arbitrary finitely presented subgroup? Kapovich conjectured
that every finitely presented group occurs \cite[Conjecture~0.11, p.~543]{KO}. We prove this with a single
ambient group.

\begin{theorem}\label{thm:main}
There exists a smooth connected complex projective surface $S$ such that
$\pi_1(S)$ contains an isomorphic copy of every finitely presented group.
One can take $K_S$ ample.
\end{theorem}

Fundamental groups are topological throughout. Higman \cite{Hig} constructed
a universal finitely presented group, so it suffices to embed that group.
For finitely generated subgroups we obtain an exact description. They
are precisely the groups admitting a recursive presentation
(Corollary~\ref{cor:fg}).

\begin{corollary}\label{cor:word}
The word problem of $\pi_1(S)$ is $\Sigma^0_1$-complete under computable
many-one reductions. In fact, for every computably enumerable set
$K\subseteq\Z_{>0}$ there are two elements $a,t\in\pi_1(S)$ with $a$ of
order two such that
\[
         [a,t^n a t^{-n}]=1\quad\Longleftrightarrow\quad n\in K
         \qquad(n\ge 1).
\]
\end{corollary}

This answers Putman's question \cite{Put} about the solvability of the
word problem for smooth projective varieties. The variety, the generators
of its fundamental group and, for a chosen complete set, the words for
$a$ and $t$ can all be fixed in advance.

\subsection{A geometric form of the embedding theorem}

In this paper a \emph{triangular presentation} consists of finitely many
letters $x$, the relations $x^2=1$, and finitely many further relators
of length at most three. Letters may repeat and may represent the identity.

\begin{theorem}\label{thm:retract}
Let $P$ be a group with a triangular presentation. There are smooth connected
complex projective surfaces $S$ and $X$ and a surjective generically finite
morphism $f:S\to X$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K_S$ is ample and $X$ is a compact arithmetic quotient of the complex
hyperbolic two-ball.
\item $f_*:\pi_1(S)\to\pi_1(X)$ is onto. Its kernel
$N$ is generated by elements of order two and admits homomorphisms
\[
                P\xrightarrow{\ j\ } N\xrightarrow{\ r\ }P,
                \qquad rj=\id_P .
\]
\end{enumerate}
\end{theorem}

Slofstra's embedding theorem for solution groups \cite[Theorem~3.1]{Slo}
puts every finitely presented group inside a group with a triangular
presentation. We recall the short reduction in Section~\ref{sec:letters}.
We can therefore take $P$ to contain Higman's universal group.
In this case every finitely presented group embeds in $N$, although
every homomorphism from $N$ to a torsion-free group is trivial.
In particular $f^*:H^1(X,\Q)\to H^1(S,\Q)$ is an isomorphism, by the description
of $H^1$ in terms of homomorphisms to $\Q$.

\subsection{Where the relations come from}

Intersect complex lines with a ball in $\C^2$. Represent each letter by
a meridian, a small circle around one of the resulting disks, and set
its square equal to one. At a double point the two local meridians
commute, so killing their product identifies them. At a triple point
killing the meridian of the exceptional curve of the blowup sets the
product of the three letters equal to one. Chains of double points let us
use a letter many times while each disk belongs to at most one triple.

There are two ways in which this plan could lose the subgroup. First,
a local relation involves meridians brought to the intersection together.
Moving each meridian independently to a common basepoint introduces
conjugations. We construct the disks and their access paths together.
In one direction, sliding these paths gives the relations on the chosen
based loops. In the other direction, reading crossings of real hypersurfaces
below the disks sends the loops back to their letters. This second construction
works for every subarrangement.

Compactness introduces a second difficulty. Passing to a compact ball
quotient forces us to work upstairs with \emph{all} translates of the
disks. Suppose $m m'=1$ identifies meridians of an original disk and a new
one. Forgetting the new disk would kill $m'$ and hence $m$. We have to
extend the assignment of letters across the new intersections.

At a deep congruence level, the disks meeting any ball of a prescribed
large radius form a copy of part of the original arrangement. This leads
to a forest whose vertices are disks and bounded clusters of intersections.
Lemma~\ref{lem:cut} turns this incidence information into a geometric cut.
In the component containing the original diagram, add clusters in order
of increasing distance. A bisector meets only the disk shared by the
incoming cluster and the earlier ones. Removing that disk from the
bisector leaves a space with cyclic fundamental group. Thus it suffices to match one meridian at
each step. The cuts escape every compact set, so the extensions give a
single homomorphism on the infinite complement.

Finally, using Stover and Toledo's theorem \cite{ST}, we construct a
branched cover with elementary abelian deck group. We pair it with a
simply connected projective variety on which we prescribe which deck
transformations have fixed points. Blowing up the fixed loci of the
diagonal action and taking the quotient fills exactly the desired loops.

\subsection{Related work}

Kapovich's conjecture arose from realization results for singular projective
varieties. Simpson \cite[Theorem~12.1]{Sim} realizes every finitely presented
group as the fundamental group of an irreducible projective variety.
Kapovich and Koll\'ar \cite[Theorem~2]{KK} realize it on a projective surface
with simple normal crossings. Kapovich \cite[Theorem~1.2]{Kap} obtains an
irreducible surface with normal crossings and Whitney umbrellas, using a
real hyperbolic Dirichlet tiling to specify how the pieces are glued.
In our construction the incidence information is carried by curves in a
smooth surface. It is the topology of their \emph{complement} that permits
the group to survive as a subgroup after the ambient variety is made smooth.

Toledo \cite{Tol} constructed smooth projective varieties whose fundamental
groups are not residually finite. For a residually finite finitely presented
group one can solve the word problem by searching in parallel for a proof of
triviality and a finite quotient detecting nontriviality. Corollary~\ref{cor:word}
rules out every decision procedure for the group constructed here.
A complementary realization question starts with an ambient K\"ahler
group. Jiang and Li \cite[Corollary~B]{JL} give a projective realization
of any such group. Here the input is the subgroup, and the construction
produces the projective surface directly.

Two precedents are particularly relevant to the proof. Allcock and Basak
\cite[Theorem~1.1]{AB} give geometric generators for complements of locally
finite hyperplane arrangements in spaces including the complex hyperbolic
ball. We need control of relations among a specific finite list of loops.
The bisector argument gives a left inverse on these generators even after
the local relations are imposed. For finite group actions Simpson
\cite[Proposition~11.2]{Sim} uses a free auxiliary action, supplied by the
Godeaux--Serre construction \cite[Proposition~15]{Ser}, to realize the
fundamental group of a global quotient stack on a smooth projective variety.
We retain selected stabilizers on the auxiliary factor. Their fixed loci
distinguish a product of two meridians from the individual meridians
(Proposition~\ref{prop:fill}).

\begingroup
\renewcommand{\contentsname}{Contents}
\tableofcontents
\endgroup

\section{Presentations and local meridians}\label{sec:letters}

\subsection{From finitely presented groups to triples}

\begin{lemma}\label{lem:slof}
Every finitely presented group embeds in a group with a triangular presentation.
\end{lemma}

\begin{proof}
Slofstra's theorem \cite[Theorem~3.1]{Slo}, with $J'=1$ and an empty
list of prescribed generators, embeds the given group in the solution
group of a finite hypergraph. Its generators $x_e$ and central letter $J$
all have square one. In the presentation of \cite[\S2.2]{Slo}, row $v$
imposes $\prod_e x_e^{A_{ve}}=J^{b_v}$ with nonnegative integer
multiplicities $A_{ve}$ and $b_v\in\{0,1\}$.
All letters with $A_{ve}>0$ in that row commute pairwise. This rule
includes positive even multiplicities, for which the corresponding
factor in the product is trivial. We impose all these commutations
and the centrality of $J$ separately. Moving $J^{b_v}$ to the left
then gives a product of commuting letters equal to one.

For two involutions $x,y$ we can impose commutation by adjoining $z$ with
$z^2=xyz=1$. Indeed $z=(xy)^{-1}$, and $(xy)^2=1$ is equivalent to $xy=yx$.
Do this separately for every required commutation. For a row
$u_1\cdots u_k=1$ of length $k>3$, use new letters for the partial products
$u_1u_2,\ldots,u_1\cdots u_{k-2}$. Starting with $v_1=u_1$, impose
\[
   v_{j-1}u_jv_j=1,\quad v_j^2=1\quad (2\le j\le k-2),
   \qquad v_{k-2}u_{k-1}u_k=1 .
\]
The partial products already have square one by commutation. Eliminating the
new letters recovers exactly the original presentation.
\end{proof}

\subsection{Giving each occurrence its own disk}\label{sub:wires}

Fix a triangular presentation of $P$. Replace inverses by the letters
themselves. A two-letter relation identifies its letters, so we can merge
them, and $x=1$ can be written $xxx=1$ in the presence of $x^2=1$. Adding
a new letter $u$ with $u^2=u^3=1$ if needed ensures that there is at
least one triple.
We now have a collection of triples in which the same letter can occur many
times, even in one triple.

Represent each triple by a vertex with three distinct incident ends, one for
each occurrence. We call these ends \emph{ports}. For each letter connect
all its ports by a tree, using new junctions of valence at most three.
For example, join two ports by an arc, and join three by a three-armed tree.
With one port terminate the arc at a new vertex. With no ports use a separate
arc between two new vertices. By inserting valence-two junctions make the
resulting graph simple, even when two ports for one letter are at the same
vertex. Its edges will be called wires.

To convert the graph back into a presentation, mark each junction once and
each triple vertex three times, once on each port. Along every wire insert
further marks, so that there are at least four steps from end to end. Each
mark now has its own index $i\in I$. Let $E_2$ be the pairs of consecutive
marks along the wires and $E_3$ the sets of three marks at the triple vertices.
We obtain
\begin{equation}\label{eq:pres}
 P=\left\langle x_i\ (i\in I)\ \middle|\
 \begin{aligned}
 x_i^2&=1 &&(i\in I),\\
 x_i x_j&=1 &&(\{i,j\}\in E_2),\\
 x_i x_j x_k&=1 &&(\{i,j,k\}\in E_3)
 \end{aligned}\right\rangle .
\end{equation}
Indeed, contraction of the equality trees recovers the given letters. The
number of subdivisions can still be chosen freely. The triples have disjoint
index sets, no pair in a triple belongs to $E_2$, and every mark has a
neighbor. The three elements in a triple commute since $x_i x_j=x_k$
has square one. In particular the order used in \eqref{eq:pres} is immaterial.

\subsection{The quotient of a complement group}\label{sub:local}

Let $\B$ be the complex hyperbolic two-ball, the space of negative lines for
a Hermitian form of signature $(2,1)$. A \emph{disk} is a nonempty section of
$\B$ by a projective line. These are precisely its complex geodesics.
We will also work with their images on smooth ball quotients.

Let $\E$ be a locally finite collection of smooth complex curves in a
complex surface $T$, with labels in $I$. We write
$U_T(\E)=T\sm\bigcup_{H\in\E} H$, omitting $T$ when $T=\B$.
Assume that the branches at a multiple point have distinct labels and in
local holomorphic coordinates are two or three distinct lines through the
origin. Each triple point has label set in $E_3$. At a double point two
labels from a triple can occur on their own.

A meridian is the positively oriented boundary of a small transverse complex
disk at a smooth point of the union, transported to the basepoint in the
complement. When specifying several local loops at an intersection we take
one common path from the global basepoint to a local one. All normal closures
below are independent of this common path. Paths are multiplied in order
of travel.

\begin{definition}\label{def:Q}
Let $Q_T(\E)$ be the quotient of $\pi_1(U_T(\E))$ by the normal closure of
the following loops.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The square of every meridian.
\item At each double point of type $\{i,j\}\in E_2$, the product of the two
local meridians.
\item At each triple point, a meridian of the exceptional curve in the
blowup at that point, viewed in the original complement.
\end{enumerate}
At all other double points only (a) applies. Write $Q(\E)=Q_{\B}(\E)$.
\end{definition}

\begin{lemma}\label{lem:local}
At a double point the two meridians commute, and at a point of type $E_2$
they become equal in the quotient. At a triple point the images in the
quotient of any three local meridians, one per branch, commute and have
product one. Here each meridian can be based independently \emph{within}
the local complement.
\end{lemma}

\begin{proof}
At a double point the local complement is homotopy equivalent to a
two-torus. At a triple point project a punctured neighborhood of the origin
to its line of directions. On the complement in a small ball this gives
a punctured-disk bundle over $\PP^1$ minus three points. In a blowup chart
$(u,v)\mapsto(u,uv)$, turning $u$ once with $v$ fixed goes around the
exceptional curve. This scalar circle generates the fundamental group of
the fiber. Killing it leaves precisely the fundamental group of the base,
by the homotopy exact sequence. The three branch meridians project to
positive puncture loops. With suitable local access paths the resulting
group, after imposing squares, is
\[
      \langle a,b,c\mid a^2=b^2=c^2=abc=1\rangle \simeq (\Z/2)^2 .
\]
It is abelian, so independent local conjugations leave the images unchanged.
\end{proof}

\section{A finite arrangement with a left inverse}\label{sec:finite}

The next proposition provides the two maps that we will preserve under
passage to an arithmetic arrangement. The map back to $P$ must also be
available when only part of the picture is visible.

\begin{proposition}\label{prop:diagram}
For suitable wire subdivisions in \eqref{eq:pres} there are disks
$\A=\{H_i:i\in I\}$ in $\B$ and based meridians $m_i$ with the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The double and triple points are exactly those in $E_2$ and $E_3$,
respectively. The ideal boundary circles of distinct disks are disjoint.
\item The assignment $x_i\mapsto m_i$ defines a homomorphism $P\to Q(\A)$.
\item For each subarrangement $\A'\subseteq\A$ there is a homomorphism
$Q(\A')\to P$ taking a meridian of $H_i\in\A'$ to a conjugate of $x_i$.
For $\A$ it takes every specified $m_i$ to $x_i$.
\item In the model with form $\diag(1,1,-\sqrt2)$ the lines can be taken
over $\Q(\sqrt2,\ii)$.
\end{enumerate}
\end{proposition}

\subsection{The projection and the horizontal graph}

Use a Siegel model and real coordinates
\[
   \B=\{(z,w)\in\C^2:\rho=\Re w-|z|^2>0\},\qquad s=\Im w .
\]
For $c\in\C$, $t\in\R$ and a common radius $r>0$ consider the line
\begin{equation}\label{eq:line}
          w=2\bar c z-|c|^2+r^2+\ii t .
\end{equation}
Forgetting $\rho$ projects its disk bijectively to the panel
\[
   |z-c|<r,\qquad s=t+2\Im(\bar c z).
\]
Over the panel the height of the disk is $h_c(z)=r^2-|z-c|^2$. We call
$(c,t)$ its center in the projection. The transformations
\[
 (z,s,\rho)\longmapsto
 (z+c_0,s+t_0+2\Im(\bar c_0z),\rho)
\]
and rotations of $z$ preserve this family. In particular we can place any
center at the origin. We first prescribe the centers along a spatial
embedding of the graph of Section~\ref{sub:wires}, before the final
subdivisions.

\begin{lemma}\label{lem:horizontal}
The graph embeds in $\C\times\R$ with coordinates $(z,t)$ so that each
closed edge is smooth with regular plane projection and satisfies
\begin{equation}\label{eq:horizontal}
                   dt=2\Im(\bar z\,dz).
\end{equation}
Near each vertex the projected edges are straight rays in a subset of three
directions spaced by $120^\circ$.
\end{lemma}

\begin{proof}
Place the vertices at distinct plane points and prescribe height zero
there. Join them by smooth immersed arcs with the given straight ends.
By general position we can arrange that the only other coincidences are
finitely many transverse double crossings away from the vertices. We need
the integral of the right side of \eqref{eq:horizontal} along each edge
to vanish, and the partial integrals at the two preimages of a crossing
to differ.

For the first condition reserve two short isolated straight intervals
in the interior of each arc. On the first we may add any prescribed signed
area. Indeed a circle tangent to the interval, traversed in one of the two
directions, contributes $\pm4\pi R^2$ to the integral if its radius is $R$.
Use sufficiently many turns to keep the circle inside the reserved
neighborhood, joining with matching tangent. The resulting regular
$C^1$ arc in arclength can be smoothed and put in general position by an
arbitrarily small $C^1$ perturbation away from the ends and second interval.
Correct the resulting small integral error on that second interval. In
coordinates where the interval is real, replacing it by $x+\ii b(x)$ for
a compactly supported bump changes the integral by $-4\int b(x)\,dx$.
A sufficiently small correction leaves all crossings untouched.

For the second condition, choose a preimage of a crossing and two short
isolated subarcs immediately before and after it, with no other crossing
preimage or vertex in between. A small normal variation on a regular arc
changes the integral with derivative equal, up to sign, to four times
the integral of the normal speed against arclength. This follows by
differentiating $2\int(x\,dy-y\,dx)$ and integrating by parts. We can
therefore make exactly opposite small changes on the two subarcs.
Only the height of the chosen preimage changes, even at a self-crossing.
Doing this at the finitely many crossings gives the claimed embedding by
integration of \eqref{eq:horizontal}.
\end{proof}

\subsection{Sampling the graph}\label{sub:sampling}

At a junction put a center at the vertex. At a triple vertex translate it
to $(0,0)$ and put the three port centers at plane distance $4r/5$ on
the three outgoing rays. Their $t$ coordinates vanish by
\eqref{eq:horizontal}. The three lines in \eqref{eq:line} have distinct
slopes and meet at
\[
                   z=s=0,\qquad \rho=9r^2/25 .
\]
On the remaining portion of each wire, between its two prescribed samples,
choose equally spaced samples in plane arclength, with spacing in
$[1.5r,1.6r]$. For small $r$ the interval of possible numbers of steps
has length tending to infinity on each edge. In particular we can take
at least four steps. Each sample is one mark of \eqref{eq:pres}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.83, line cap=round, font=\small]
\begin{scope}
\foreach \a in {0,120,240}{
 \draw[black!55] (0,0)--(\a:2.9);
 \draw[ink,fill=ink!5,fill opacity=.55] (\a:1.55) circle (1);
}
\draw[copper,thick] (0,0) circle (1);
\fill[copper] (0,0) circle (2.5pt);
\foreach \a in {0,120,240}{
 \fill[ink] (\a:1.55) circle (2pt);
 \fill[black] (\a:.775) circle (1.5pt);
}
\node at (.2,-3.53) {Junction};
\end{scope}
\begin{scope}[xshift=8cm]
\foreach \a in {0,120,240}{
 \draw[black!55] (0,0)--(\a:3.75);
 \draw[ink,fill=ink!5,fill opacity=.55] (\a:2.35) circle (1);
 \draw[copper,thick] (\a:.8) circle (1);
 \fill[copper] (\a:.8) circle (2.5pt);
 \fill[ink] (\a:2.35) circle (2pt);
 \fill[black] (\a:1.575) circle (1.5pt);
}
\fill[black] (0,0) circle (1.5pt);
\node at (.2,-3.53) {Triple};
\end{scope}
\end{tikzpicture}
\caption{The $z$-projections at scale $r=1$, with step $1.55$. The small
black dots mark actual intersections. On the left one central disk meets
the three outer disks separately. On the right three inner disks meet at
the vertex. Each circle bounds the projection of one panel.}
\label{fig:samples}
\end{figure}

\begin{lemma}\label{lem:panels}
For sufficiently small $r$ consecutive samples give a transverse double
point. The closed panels of distinct samples are disjoint except for
consecutive pairs and pairs of ports of a common triple. In each exceptional
pair the plane distance between centers is greater than $r$.
\end{lemma}

\begin{proof}
For consecutive samples translate and rotate so their coordinates are
$(0,0)$ and $(d,u)$ with $d>0$. Uniformly on the finitely many smooth
edges we have
\[
                 1.45r<d<1.65r,\qquad u=O(r^3).
\]
Indeed arclength $\ell$ from the first sample gives
$z(\ell)=v\ell+O(\ell^2)$, $z'(\ell)=v+O(\ell)$ with $|v|=1$.
The linear term in $\bar z z'$ is real, so \eqref{eq:horizontal}
gives the cubic bound. Solving the two line equations gives
\[
                     z=d/2-\ii u/(2d).
\]
This lies inside both projected disks and the slopes differ. For two ports
the distance between centers is $4\sqrt3\,r/5>r$.

To exclude other overlaps, suppose there are coincident closed panel
projections for a sequence $r\to0$. At such a coincidence
$|c-c'|\le2r$ and $|t-t'|\le 2|c-c'|\,|z|=O(r)$, since the drawing is
bounded. By compactness and injectivity of the spatial embedding, after
passing to a subsequence the two sample parameters converge to the
same point of the graph. This is where the heights at plane crossings
matter.

On one edge, at small parameter separation, the ratio of chord length
to plane arclength tends uniformly to one. Two or more steps cost at
least $3r$ in arclength. At a vertex the rays are straight. On different
rays at a junction the nearest off-center samples are separated by at least
$1.5\sqrt3\,r$. At a triple, unless both samples are ports, the two radial
distances on different rays are at least $0.8r$ and $2.3r$ in some order.
The angle is $120^\circ$, so here too the chord exceeds $2r$.

These estimates leave just the stated pairs. In the graph of these pairs
the only triangles are the designated triples. Indeed after the three
ports of each triple are contracted the wires run along a subdivided
simple graph, with at least four steps per wire. Thus no third disk passes
through a wire intersection.
\end{proof}

This proves Proposition~\ref{prop:diagram}(i). For a pair with intersecting
panels the two projective lines already meet in the open ball, hence have
no further intersection at infinity. The other closed panels are disjoint,
and all the disks in \eqref{eq:line} have bounded closure in this chart.

\subsection{Reading a loop}\label{sub:read}

We construct the homomorphism back to $P$ first. Retain any subset of
the disks. Under each retained disk put the real hypersurface
\begin{equation}\label{eq:sheet}
        s=t_i+2\Im(\bar c_i z),\qquad 0<\rho<h_{c_i}(z).
\end{equation}
It is relatively closed in the complement, since the upper boundary
belongs to the missing disk. Two such hypersurfaces that meet have
independent defining differentials, since their centers have different
$c_i$ by Lemma~\ref{lem:panels}. Thus a generic path crosses them one
at a time. Starting above height $r^2$, read a generic
loop by multiplying the letters $x_i$ at crossings of these hypersurfaces,
in order and independently of sign.

This gives a homomorphism on the complement group. To see homotopy
invariance, take a small neighborhood of a point of the complement.
It misses every hypersurface absent at the point, and each one present
is locally two-sided. Their letters commute by Lemma~\ref{lem:panels}
and \eqref{eq:pres}. For a path in this neighborhood with endpoints
off the hypersurfaces the word therefore depends only on the sides of
its endpoints. Indeed the parity of the crossing count is determined
separately for each hypersurface. Subdivide a homotopy into cells mapping
into such neighborhoods, perturbing the vertices off the hypersurfaces
and taking generic edge paths in the same neighborhoods. The word around
every cell is trivial. This argument includes points where more than two
hypersurfaces meet.

At the center of $H_i$ no other closed panel is present, by the distance
bound in Lemma~\ref{lem:panels}. Take a common basepoint $b$ in $\rho>r^2$,
travel in this contractible region and descend vertically to just above
the center. A small positively oriented circle there in the complex
$w$-direction, with this access path, gives our $m_i$. It crosses
\eqref{eq:sheet} once and reads $x_i$. The smooth part of each disk
after the other disks are deleted is connected, so any other meridian of
that disk reads a conjugate.

At an intersection point no unrelated closed panel occurs. Otherwise
three pairwise overlapping panels would give a triangle other than a
designated triple, or the point would already be the intersection of
the three ports. In a small neighborhood only incident letters are
therefore read, and these commute. The parity for each incident letter
is the winding number modulo two of
\[
             w-2\bar c_i z+|c_i|^2-r^2-\ii t_i
\]
about zero, because the cut is the inverse image of the negative real
ray. A branch meridian reads its own letter locally, and the scalar circle
at a triple reads all three once. After common transport the local words
are simultaneously conjugated. Thus all relators in Definition~\ref{def:Q}
are killed. If only two ports of a triple are retained, we have only a
double point and there is no product to kill there. This proves (iii).

\subsection{Sliding the chosen meridians}\label{sub:slide}

For (ii) we need the \emph{same based meridian} $m_i$ at every intersection
on $H_i$. Call distinct marks neighbors if their closed panels meet.
Lemma~\ref{lem:panels} lists these pairs in the full diagram.

\begin{lemma}[Separation of neighbors]\label{lem:neighbors}
For sufficiently small $r$, let $p\in H_i\cap H_k$ with $k\ne i$ and
let $j$ be a neighbor of $i$ with $p\notin H_j$. Then $|c_j-c_k|>2r$
and $|q-c_j|>r$, where $(q,s_q)$ is the projection of $p$.
\end{lemma}

\begin{proof}
Both $j$ and $k$ are neighbors of $i$. Consider the position of $i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Interior of a wire.} The two neighbors are the samples on
either side of $i$. The plane arclength $\ell$ between them lies in
$[3r,3.2r]$. In arclength coordinates Taylor's formula gives
$|c_j-c_k|=\ell+O(\ell^2)>2r$ for small $r$, uniformly over the finitely
many smooth edges.
\item \emph{Junction} (Figure~\ref{fig:samples}, left). The two neighbors
are first samples on distinct straight rays at $120^\circ$. Their distances
$a,b$ from the junction are at least $1.5r$, so
$|c_j-c_k|^2=a^2+ab+b^2\ge 3(1.5r)^2>4r^2$.
\item \emph{Port} (Figure~\ref{fig:samples}, right). The neighbors of $i$
are the two companion ports and the next sample outward on the wire.
If $j,k$ were both
companion ports, $p$ would be the triple point and lie on $H_j$.
Thus one is the outward sample, at distance at least $0.8r+1.5r=2.3r$
from the vertex. The other is a port at distance $0.8r$ on a ray making
an angle of $120^\circ$ with the first. Their separation exceeds $2.3r$.
\end{enumerate}
Since $|q-c_k|<r$, we get $|q-c_j|\ge |c_j-c_k|-|q-c_k|>r$.
\end{proof}

Fix an intersection $p$ on $H_i$ with projection $(q,s_q)$. Follow
the segment $z_\tau=(1-\tau)c_i+\tau q$ in the panel of $H_i$, taking
$s=t_i+2\Im(\bar c_i z_\tau)$. We claim that for $0\le\tau<1$ the disk
$H_i$ is strictly above every other disk over this panel point.
Only neighbors $j$ can occur there. The height difference
\begin{equation}\label{eq:height}
             h_{c_i}(z)-h_{c_j}(z)=|z-c_j|^2-|z-c_i|^2
\end{equation}
is real affine on the whole $z$-plane. At $c_i$ it equals
$|c_i-c_j|^2$. At $q$ it is zero if $p\in H_j$, and strictly positive
otherwise by Lemma~\ref{lem:neighbors}, since then $h_{c_j}(q)<0$.
Consequently
\[
   h_{c_i}(z_\tau)-h_{c_j}(z_\tau)
        \ge (1-\tau)|c_i-c_j|^2>0 \qquad (0\le\tau<1).
\]

Fix $\tau_0<1$. The lifted segment on $H_i$ for $0\le\tau\le\tau_0$
is compact and misses every other disk. We can therefore move small
circles of a common radius in the complex $w$-direction along it,
shrinking the initial circle if needed. Reach the upper point of each
circle by vertical descent from $\rho>r^2$. The inequality keeps the
entire descent clear of other disks. The top paths from $b$ can be
chosen continuously in the contractible top region. Returning along
the same paths gives a based homotopy of $m_i$.

For clarity, choose a small coordinate ball at the intersection, then a
point vertically above the intersection by a small excess height
$\epsilon$ inside that ball. Near the projection of the intersection all
incident disks are below this fixed height, by continuity. Other closed
panels miss a neighborhood of the projection. Truncate the segments for
all incident disks so close to their endpoints that, below this height,
the remaining descents and small circles lie in the coordinate ball.
Above this height their access paths can be brought to a single descent
to the chosen point, followed by short paths at the fixed height. This
homotopy uses the straight motion of the projected endpoints in that
neighborhood and the contractibility of the top region. We are left with
one common path and independent \emph{local} basings. Lemma~\ref{lem:local}
now gives all relations of \eqref{eq:pres} on the $m_i$.

\subsection{Lines over a number field}\label{sub:rational}

Pass to the bounded model in Proposition~\ref{prop:diagram}(iv).
Approximate by lines over the dense field $E=\Q(\sqrt2,\ii)$. For each
triple first choose a nearby $E$-point and then three nearby $E$-lines
through it. These choices are independent because the triples have
disjoint index sets. Choose the remaining lines individually. All desired
double points stay interior and transverse. Unwanted intersections stay
away from the closed ball by compactness.

Here is the isotopy justification for carrying the complement data along.
Join the choices by small smooth paths in the coordinates just used.
Near a multiple point a time-dependent affine transformation carries the
moving configuration from its initial position. For three directions this
uses the simply transitive action of $\mathrm{PGL}_2(\C)$ on ordered
triples of distinct directions and a local lift to $\mathrm{GL}_2(\C)$.
For two directions choose a third one smoothly. Along the remaining parts
of the disks use smooth submanifold charts, also at the sphere since the
disks meet it transversely. The local velocity fields patch by a partition
of unity on the closed ball. Having the prescribed normal velocity on
each disk and being tangent to the sphere are affine conditions on the
fields. We may keep the affine fields near the multiple points, so the
flow there also transports the scalar circles. The flow takes every
subarrangement to its perturbation and preserves positive meridians.
This finishes the proof of Proposition~\ref{prop:diagram}.

\section{Uniform control of the arithmetic translates}\label{sec:arith}

We now fix the diagram of Proposition~\ref{prop:diagram}. The scale on
which it is to be copied will be chosen in Sections~\ref{sec:forest}
and~\ref{sec:cut}. All distances are normalized by
$d(0,z)=\operatorname{arctanh}\|z\|$ in unit ball coordinates.

\subsection{The lattice}

Take $F_0=\Q(\sqrt2)$, $E=F_0(\ii)$ and
$h=\diag(1,1,-\sqrt2)$. At the specified complex place this form has
signature $(2,1)$. At the other place up to conjugation it is positive
definite. In particular $h$ is anisotropic over $E$. Choose integral
positive normal vectors $v_i\in\cO_E^3$ such that $H_i$ is the set of
negative lines orthogonal to $v_i$. Define
\[
 \widetilde\Gamma_k=
 \{g\in\mathrm U(h,\cO_E): g\equiv 1\bmod 3^k\cO_E\},\qquad
 \Gamma_k=\text{projective image of }\widetilde\Gamma_k .
\]
We use the construction of compact congruence ball quotients of simple
type in Stover--Toledo \cite[\S3.1]{ST}. For large $k$ the quotient
$X_0=\Gamma_k\backslash\B$ is smooth and projective.

We give the level comparison because the congruence hypothesis will be
used again for the branch divisors. In the unitary similitude description
of \cite[\S3.1]{ST} take the lattice stabilizer at the finite places and
impose the principal condition at $3$. On the component of the identity
a rational similitude in this level preserves $\cO_E^3$. Its multiplier
$\mu$ is a unit of $F_0$ by determinants and is positive at both real
places by the signatures. Such units are squares since the unit group
of $\Q(\sqrt2)$ is generated by $-1$ and $1+\sqrt2$, the latter of norm
$-1$. Write $\mu=u^2$. We have $\mu\equiv1\bmod 3^k$ by the first
diagonal entry of $h$. Since $3$ is inert in $F_0$ and odd, one of
$u-1,u+1$ is divisible by $3^k$. Choose the sign so that $u\equiv1$.
Division by $u$ gives a representative in $\widetilde\Gamma_k$ with the
same projective action. The reverse inclusion is immediate.

To see that $\Gamma_k$ is torsion-free, write its faithful conjugation
action on $M_3(\cO_E)$ in a $\Z$-basis. The resulting integer matrices
are congruent to the identity modulo $3$. An element of prime order
$\ell$ would have the form $I+3^a A$ with $a\ge1$ and some entry of $A$
not divisible by $3$. In that entry of $(I+3^a A)^\ell-I$ the linear
term has $3$-adic valuation $a+v_3(\ell)$. For $\ell\ne3$ all higher
terms have valuation at least $2a$. For $\ell=3$ the quadratic and cubic
terms have valuations at least $2a+1$ and $3a$, respectively. In either
case the linear term alone has minimal valuation, so the sum is nonzero.

\subsection{One isometry for a whole neighborhood}

Write $\Gamma=\Gamma_k$ and set
\[
                 \D=\{\gamma H_i:\gamma\in\Gamma,\ i\in I\},
\]
retaining the label $i$ and counting identical disks just once. We need
the following uniformity also far from a fundamental domain.

\begin{proposition}\label{prop:localcopy}
For every $R<\infty$ and all sufficiently large $k$, the disks of $\D$
meeting any one ball of radius $R$ have distinct labels. A single
holomorphic isometry carries these disks, as whole disks with their
labels, to a subarrangement of $\A$. In particular the labeling is
well defined.
\end{proposition}

\begin{proof}
For every occurrence of a disk use a normal $w=g v_i$ with
$g\in\widetilde\Gamma_k$. Its $h$-length is fixed by $i$. At the definite
place its Euclidean norm is therefore bounded. At the distinguished
place move the center of the given ball to the origin by a common unitary
map. All the transformed normals are bounded in Euclidean norm by a
constant depending only on $R$ and the list of lengths. Indeed the
orthogonal complement of a negative line is positive definite, and the
fixed-length spheres in these complements form a compact bundle over the
closed metric ball about the origin.

It follows that every pairing $h(w,w')$ is bounded at both places, with
bounds independent of the center. Since $\cO_E$ is a lattice in
$\C\times\C$ under the two embeddings, these pairings range over a
\emph{finite} set. But for occurrences of labels $i,j$ we have
\[
                    h(w,w')\equiv h(v_i,v_j)\pmod{3^k\cO_E}.
\]
For sufficiently large $k$ this forces equality simultaneously for all
pairs at all centers. The common change of coordinates was used only for
bounding the pairings.

For equal labels it follows that $h(w-w',w-w')=0$, whence $w=w'$ by
anisotropy over $E$. Two distinct original normals span a nondegenerate
plane. Indeed a degenerate plane would have an isotropic radical
orthogonal to both normals, giving a common ideal point. Thus the same
two labels on the translated side span a nondegenerate plane as well,
and in particular cannot give one disk. For the whole list each span
is nondegenerate, being a positive line, such a plane or the entire space.
Consequently the nullspace of its Gram matrix is precisely the space of
linear dependencies. The assignment $w\mapsto v_i$ extends to an isometry
of spans, which extends over their orthogonal complements by equality
of signatures. Its projectivization has the asserted property.
\end{proof}

The collection $\D$ is locally finite, by the same boundedness argument
for the normals themselves on a fixed compact ball. For each $i$ the image
of $H_i$ on $X_0$ is a closed smooth embedded totally geodesic curve $D_i^0$.
Indeed its full inverse image is a locally finite union of disjoint
disks of label $i$. It is algebraic by projectivity. Proposition~\ref{prop:localcopy}
describes all multiple points. In particular a double point formed by two
ports of a triple, if the third is absent, carries only the square
relations.

Fix an intersection $o$ of $\A$. Choose $R_0$ larger than the diameter
of the finite set of intersections, so that the ball about
$o$ of radius $R_0$ contains all original intersections, the basepoint
$b$, the based meridians and the compact paths and homotopies establishing
the defining relations on them. This is a finite list by \eqref{eq:pres}.
Every original disk meets this ball. Once $R\ge R_0$ and the proposition
holds, no other disk meets that ball, since its label would already be
present. Hence we have a homomorphism
\begin{equation}\label{eq:j}
                    j:P\longrightarrow Q(\D),\qquad x_i\longmapsto m_i .
\end{equation}
The next two sections construct its left inverse.

\section{The forest of intersections}\label{sec:forest}

Intersections close to each other should be treated together. The
congruence argument gives a gap between the diameter of such a group of
intersections and the distance to the next one. Negative curvature keeps
a path through several groups from returning.

\subsection{Two estimates in the ball}

For $x,u,v\in\B$ write
\[
              \gp{u}{v}{x}=\tfrac12(d(x,u)+d(x,v)-d(u,v)).
\]
This product is $1$-Lipschitz in each of $u,v$. In unit ball coordinates
we have
\begin{equation}\label{eq:product}
       \left|\gp{u}{v}{0}+\tfrac12\log|1-\ip{u}{v}|\right|\le c
\end{equation}
for an absolute $c$. Indeed, evaluating the Hermitian form on the
negative lifts $(u,1),(v,1)$ gives the distance formula
\[
 \cosh d(u,v)=
 \frac{|1-\ip{u}{v}|}{\sqrt{(1-\|u\|^2)(1-\|v\|^2)}}
 = |1-\ip{u}{v}|\cosh d(0,u)\cosh d(0,v).
\]
The formula also follows by moving one point to $0$, since the middle
expression is invariant under projective unitary maps. Now use
$0\le s-\log\cosh s\le\log2$ for $s\ge0$.

We will use the product inequality
\begin{equation}\label{eq:delta}
 \gp{u}{w}{x}\ge\min\{\gp{u}{v}{x},\gp{v}{w}{x}\}-\delta
\end{equation}
with a fixed constant $\delta$. For a direct verification move $x$ to $0$
and put $M=\max\{|1-\ip{u}{v}|,|1-\ip{v}{w}|\}$. Then
$\|u-v\|^2,\|v-w\|^2\le2M$ and $1-\|v\|^2\le2M$.
Expanding $\ip{u-v}{w-v}$ gives $|1-\ip{u}{w}|\le6M$.
Apply \eqref{eq:product}.

Choose $D\ge1$ bounding the diameter of the set of intersections of
$\A$, with $D<R_0$ (enlarge $R_0$ once if necessary). There is also a finite constant $A$ with
\begin{equation}\label{eq:distinct}
   \gp{y}{z}{p}\le A\qquad
   (y\in H_i,\ z\in H_j,\ i\ne j,\ p\text{ an intersection of }\A).
\end{equation}
Move $p$ to zero. On the product of the two closed disks in the closed
ball, $1-\ip{y}{z}$ could vanish only at a common boundary point.
Proposition~\ref{prop:diagram}(i), compactness and \eqref{eq:product}
give the bound. The point $p$ need not lie on either disk.

\subsection{Clusters and paths}

Choose $L$ large in terms of $R_0,D,A,c,\delta$. All lower bounds on $L$
below involve only these data. We take the congruence level of
Proposition~\ref{prop:localcopy} for $R=3L$ \emph{after} fixing $L$.
Count each actual intersection of $\D$ once, even at a triple.
If two intersections are at distance at most $2L$, all their incident
disks occur in a common local copy and hence the distance is at most $D$.
For $L>D$ it follows that
\[
                  p\sim p'\quad\Longleftrightarrow\quad d(p,p')\le L
\]
is transitive. Its equivalence classes will be called \emph{clusters}.
They are finite by local finiteness, have diameter at most $D$ and have
mutual distances greater than $L$.

Write $\D_C$ for the disks incident to a cluster $C$, that is, passing
through at least one intersection in $C$. They form a labeled isometric
copy of a subarrangement of $\A$. Every intersection between disks of
$\D_C$ belongs to $C$. In fact their \emph{whole} disks were carried to
the original arrangement, so this intersection is at distance at most
$D$ from an intersection already in $C$. The cluster $C_0$ containing
$o$ has $\D_{C_0}=\A$ by the absence of extra disks near the original
diagram.

Form the bipartite graph $\mathcal T$ with vertices the clusters and
the disks, joining $C$ to the members of $\D_C$. Every disk has an
incident cluster since it is a translate of an original disk with an
intersection. Choose $p_C\in C$ for each cluster, with $p_{C_0}=o$.
The point $p_C$ is within $D$ of every disk at $C$.

\begin{lemma}\label{lem:turn}
Put $B=A+2D+\delta$ and suppose $L>2B+1$. The graph $\mathcal T$ is a
forest. For a path without immediate reversals
\[
              C'_0,H_1,C'_1,\ldots,H_m,C'_m,\qquad p_j=p_{C'_j},
\]
the distances $d(p_0,p_j)$ increase by more than $L-2B$ at each step.
If $m\ge1$, $K\in\D_{C'_m}$ and $K\ne H_m$, then
\begin{equation}\label{eq:turn}
                     \gp{p_0}{y}{p_m}\le B\qquad(y\in K).
\end{equation}
\end{lemma}

\begin{proof}
At an interior cluster, move $p_{j-1}$ and $p_{j+1}$ by at most $D$
to $H_j$ and $H_{j+1}$, respectively. These disks are distinct in the
local copy at $C'_j$. By \eqref{eq:distinct},
\[
               \gp{p_{j-1}}{p_{j+1}}{p_j}\le A+2D=B-\delta .
\]
The same bound holds with $j=m$ and $y$ in place of $p_{j+1}$.
Here it is essential that \eqref{eq:distinct} controls points arbitrarily
far out on the disks.

We can replace $p_{j-1}$ by $p_0$ in these inequalities at the cost
of just one $\delta$ in total. The first turn already has this form.
If $\gp{p_0}{p_j}{p_{j-1}}\le B$, then
\[
       \gp{p_0}{p_{j-1}}{p_j}
       =d(p_{j-1},p_j)-\gp{p_0}{p_j}{p_{j-1}}>B .
\]
In \eqref{eq:delta} take $u=p_{j-1}$, $v=p_0$, $x=p_j$, and let $w$
be the next point or the terminal $y$. Since the left side is at most
$B-\delta$, we get $\gp{p_0}{w}{p_j}\le B$. This proves the induction.
The first step has length greater than $L$, and thereafter
\[
  d(p_0,p_{j+1})-d(p_0,p_j)
        =d(p_j,p_{j+1})-2\gp{p_0}{p_{j+1}}{p_j}>L-2B .
\]
A reduced cycle starting at a cluster is therefore impossible.
\end{proof}

\section{Bisectors and the retraction}\label{sec:cut}

Work in the component of $\mathcal T$ containing $C_0$. Order its
clusters by nondecreasing $d(o,p_C)$, breaking ties arbitrarily. This
is an enumeration, since a bounded ball contains only finitely many
intersections. In the infinite case the distances tend to infinity.
By Lemma~\ref{lem:turn}, all clusters on the path to a given cluster
from $C_0$ precede it, except for the endpoint itself.

Retain all disks at the clusters of an initial segment. The resulting
subgraph, including these disks and their incidences with the chosen
clusters, is a connected subtree. If two retained disks meet, their
intersection belongs to a chosen cluster. Indeed the length-two path
through the cluster of intersection has to be the unique path in the
tree. In particular every retained intersection has its full list of
incident disks.

Let $C$ be the next cluster and let $H$ be the disk just before it
on the path from the root. Precisely one disk of $\D_C$ has already
been retained, namely $H$, since a second would give a cycle. Denote
the previously retained arrangement by $\E_-$ and put $\E_+=\D_C$.
We call the disks of $\E_-\sm\{H\}$ old and those of $\E_+\sm\{H\}$ new.

\subsection{Separating entire disks}

\begin{lemma}\label{lem:cut}
Set $q=p_C$ and $S=d(o,q)$. For all sufficiently large $L$, uniformly
at every step, there are unit ball coordinates $w=(w_1,w_2)$ in which
\begin{align*}
 \Re w_1<0 &\quad\text{on all old disks and on the metric ball }
                         \overline B(o,S/2),\\
 \Re w_1>0 &\quad\text{on all new disks}.
\end{align*}
The disk $H$ meets both sides. In particular the intervening bisector
meets just $H$ among the disks of $\E_-\cup\E_+$.
\end{lemma}

\begin{proof}
We first estimate how much of the direction from $o$ to $q$ is shared by
a point $z$ on each disk, as measured by $\gp{q}{z}{o}$. For a new disk
the path from $C_0$ to $C$ ends with a turn from $H$ onto this disk.
Thus \eqref{eq:turn} gives
\begin{equation}\label{eq:new}
              \gp{q}{z}{o}=S-\gp{o}{z}{q}\ge S-B .
\end{equation}

For an old disk $K$, follow the unique path \emph{from $C$ to $K$}.
It goes through $H$, then reaches $K$ through an earlier cluster with
representative $p$. The disk entering that cluster is different from $K$,
even if it is $H$ itself. Applying \eqref{eq:turn} in this direction
gives $\gp{q}{z}{p}\le B$ for $z\in K$, or
\[
                 d(q,z)\ge d(q,p)+d(p,z)-2B .
\]
Use $d(o,z)\le d(o,p)+d(p,z)$, $d(o,p)\le S$ by the ordering, and
$d(q,p)>L$ by separation. It follows that
\begin{equation}\label{eq:old}
              \gp{q}{z}{o}\le
              \tfrac12(S+d(o,p)-d(q,p))+B < S-L/2+B .
\end{equation}
This use of the ordering handles several earlier clusters attached along
the same $H$. There is no need to order their points along that disk.

Choose unit ball coordinates $z$ with $o=0$ and $q=(\tanh S,0)$.
Exponentiating \eqref{eq:product} gives
\[
 e^{-2\gp{q}{z}{o}-2c}\le |1-(\tanh S)z_1|
                         \le e^{-2\gp{q}{z}{o}+2c}.
\]
Use the upper bound with \eqref{eq:new} on new disks and the lower
bound with \eqref{eq:old} on old disks. Replacing $\tanh S$ by $1$
changes the modulus by at most $1-\tanh S\le 2e^{-2S}$, so
\begin{align*}
 |1-z_1|&\le (e^{2B+2c}+2)e^{-2S} &&\text{on new disks},\\
 |1-z_1|&\ge (e^{L-2B-2c}-2)e^{-2S} &&\text{on old disks}.
\end{align*}
Put $\lambda=e^{-2S+L/2}$. Since $S>L$, we may fix $L$ so large that
the first bound is less than $\lambda<1$ and the second exceeds $2\lambda$
at every step. Also $|1-z_1|\ge1-\tanh(S/2)\ge e^{-S}>2\lambda$
on $\overline B(o,S/2)$. Thus the ratio
\[
                         \frac{|1-z_1|}{|1+z_1|}
\]
is less than $\lambda$ on new disks and greater than $\lambda$ on old
disks and the indicated ball. For the first assertion use
$|1+z_1|\ge 2-|1-z_1|$, and for the second use $|1+z_1|<2$.

We chose this ratio so that the cut becomes flat in another ball chart.
Set $a=\tanh(S-L/4)$, so $(1-a)/(1+a)=\lambda$, and change coordinates by
\begin{equation}\label{eq:chart}
       w_1=\frac{z_1-a}{1-a z_1},\qquad
       w_2=\frac{\sqrt{1-a^2}\,z_2}{1-a z_1}.
\end{equation}
This is a projective automorphism of the ball. Since
\[
           \frac{1-w_1}{1+w_1}=\lambda^{-1}\frac{1-z_1}{1+z_1},
\]
the inequality for the new disks is exactly $\Re w_1>0$ and the other
inequality gives $\Re w_1<0$. By the distance formula the intervening
wall $\Re w_1=0$ is the bisector of $(b',0)$ and $(-b',0)$ for any real
$0<b'<1$.

Finally $H$ is incident both to $C$ and to
its preceding cluster. In each of these clusters it meets another disk,
new at $C$ and old at the preceding cluster. These intersections put
points of $H$ on opposite sides.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,line cap=round]
\begin{scope}[xshift=-3.4cm]
\node[draw, circle, inner sep=2pt] (h) at (0,0) {$H$};
\foreach \v/\x/\y/\lab in {p/-1.52/1.08/C',u/-1.52/-1.08/C'',q/1.72/0/C}{
 \node (\v) at (\x,\y) {$\lab$};
 \draw[thick] (h)--(\v);
}
\foreach \v/\x/\y in {p/-2.65/1.08,u/-2.65/-1.08}{
 \draw[ink,thick] (\v)--(\x,\y) circle (3.2pt);
}
\foreach \y in {-.78,.78}{
 \draw[copper,thick] (q)--(2.86,\y) circle (3.2pt);
}
\end{scope}
\begin{scope}[xshift=3.35cm,xscale=2.13,yscale=2.13]
\fill[ink!5] (0,1) arc[start angle=90,end angle=270,radius=1]--cycle;
\fill[copper!6] (0,1) arc[start angle=90,end angle=-90,radius=1]--cycle;
\draw (0,0) circle (1);
\draw[densely dashed] (0,-1)--(0,1) node[above] {$W$};
\draw[thick] (-1,0)--(1,0) node[right] {$H$};
\foreach \x/\n in {-.75/C',-.32/C''}{
 \draw[ink,thick] (\x,{-sqrt(1-\x*\x)})--(\x,{sqrt(1-\x*\x)});
 \fill[ink] (\x,0) circle (1pt) node[above right,inner sep=2pt] {$\n$};
}
\foreach \x in {.57,.71}{
 \draw[copper,thick] (\x,{-sqrt(1-\x*\x)})--(\x,{sqrt(1-\x*\x)});
 \fill[copper] (\x,0) circle (1pt);
}
\node[copper] at (.42,.21) {$C$};
\end{scope}
\end{tikzpicture}
\caption{Two earlier clusters $C',C''$ can both be incident to $H$.
In the schematic real slice on the right the old disks lie to the left
of $W$, the new disks to the right. Only $H$ crosses the bisector.}
\label{fig:cut}
\end{figure}

\subsection{Extending one homomorphism}

Fix $L$ satisfying the preceding bounds and $L>2R_0$, then take the
level of Proposition~\ref{prop:localcopy} for $R=3L$. All original
based loops stay on the old side.

\begin{lemma}\label{lem:glue}
Suppose $\phi_-:\pi_1(U(\E_-),b)\to P$ kills the prescribed relations
and takes each meridian of label $i$ to a conjugate of $x_i$. Then there
is a homomorphism $\phi:\pi_1(U(\E_-\cup\E_+),b)\to P$ with the same
properties, agreeing with $\phi_-$ on every based loop contained in
$\Re w_1<0$.
\end{lemma}

\begin{proof}
Let $W=\{\Re w_1=0\}\cap\B$. In this chart $H$ is the intersection of
an affine complex line with the ball. By Lemma~\ref{lem:cut} it crosses $W$
transversely. Thus $W$ is an open real three-ball and $W\cap H$ is an
open straight chord. In particular
\begin{equation}\label{eq:chord}
                  \pi_1(W\sm H)\simeq\Z,
\end{equation}
generated by a meridian of $H$. For example, retract radially from a point
of the chord onto a small sphere with two points removed. Transversality
identifies a small circle about the chord with a meridian in the four-ball
up to orientation.

Cut the combined complement along $W\sm H$. Its two relatively closed
sides are path connected, by general position for paths, and meet along
a collared hypersurface. We can thicken the sides by collars to apply
van Kampen, with no uniform width near the ideal sphere required.
The negative side includes into $U(\E_-)$ and the positive side into
$U(\E_+)$. We only need to \emph{restrict} homomorphisms from these two
full complements to their respective sides.

Choose a basepoint on $W\sm H$ and a path from $b$ to it on the negative
side. Use this path to change the basepoint of $\phi_-$.
Propositions~\ref{prop:localcopy} and~\ref{prop:diagram}(iii) supply
a homomorphism for $\E_+$ at the new basepoint. The two restrictions
on \eqref{eq:chord} take a generator to conjugates of the same $x_i$,
where $i$ labels $H$. An orientation change is immaterial since $x_i^2=1$.
Conjugate the entire positive-side homomorphism so the images agree.
Van Kampen gives the desired homomorphism upon changing the basepoint
back to $b$. Only the positive-side map was conjugated, giving the
asserted equality on old-side loops.

Every intersection is strictly on one side, since at least one of its
disks is different from $H$. Its local relators are killed there and
hence also after arbitrary common transport. A smooth meridian of each
disk may likewise be chosen on one side. Its conjugacy class suffices
for all meridians on that disk, including their squares.
\end{proof}

\subsection{The infinite arrangement}

\begin{proposition}\label{prop:retract}
The homomorphism $j$ in \eqref{eq:j} has a left inverse $r:Q(\D)\to P$.
\end{proposition}

\begin{proof}
Write $\E_n$ for the arrangement retained up to and including the $n$th
cluster, starting with $\E_0=\A$. Start with the reading homomorphism
of Proposition~\ref{prop:diagram}(iii), and at each step use
Lemma~\ref{lem:glue} to obtain
$\phi_n:\pi_1(U(\E_n),b)\to P$. To compare maps with different domains
pull them all back along the inclusions $U(\D)\subseteq U(\E_n)$.
This gives homomorphisms $\psi_n$ on the single group $\pi_1(U(\D),b)$.

At a step of distance $S$, Lemma~\ref{lem:cut} places $\overline B(o,S/2)$
on the old side of the bisector. By Lemma~\ref{lem:glue} the two successive
homomorphisms therefore agree on every based loop in that ball.
Every loop has compact image. Thus $\psi_n$ is eventually constant on
each group element, and taking the eventual value gives a homomorphism
$\psi$ to $P$. For a finite component take the last map. Throughout,
$\psi_n(m_i)=x_i$ for the specified loops at the root.

A local relator in the root component is killed at every stage after
its cluster has been added. For a meridian square it suffices that one
cluster incident to its disk has been added. At an intersection in a
different component none of the incident disks is ever retained, so a
small local representative contracts in each retained complement, by
local finiteness. The same holds for a smooth meridian in that component.
Thus $\psi$ kills the full normal subgroup of Definition~\ref{def:Q}.
The induced map $r$ has $rj=\id_P$ on the generating letters.
\end{proof}

\clearpage
\section{From the ball to a branched cover}\label{sec:cover}

We next identify a quotient of a curve complement group on a compact
surface whose kernel over the surface group is $Q(\D)$. We also prepare
a finite cover in which the local words to be killed have distinguishable
monodromies.

\subsection{Square roots on a common cover}

\begin{lemma}\label{lem:roots}
There is a connected finite unramified cover $p:X\to X_0$ on which all
the line bundles $\cO_X(D_i)$, $D_i=p^*D_i^0$, have square roots.
\end{lemma}

\begin{proof}
We use the finite central extension assertion of Stover--Toledo
\cite[Theorem~1.2]{ST}. For a smooth compact congruence ball quotient
of simple type in dimension two it applies to an integral class in the
span of the Poincar\'e duals of totally geodesic divisors. For each $i$
the class
\[
      c_i=c_1(\cO_{X_0}(D_i^0))\in H^2(X_0,\Z)=H^2(\Gamma,\Z)
\]
is itself such a dual. The equality uses contractibility of $\B$.
By that theorem the central extension of $\Gamma$ by $\Z/2$ classified
by $c_i\bmod 2$ is residually finite.

Choose a subgroup of finite index in this extension missing the nonzero
central element of the kernel. It maps isomorphically to its image in
$\Gamma$. Its inverse on that image splits the restricted extension.
Intersect these images for all $i$, and let $X$ be the resulting finite
cover. Then $p^*c_i\bmod 2=0$ for every $i$. By the analytic Kummer
sequence
\[
       1\longrightarrow\{\pm1\}\longrightarrow\cO_X^*
       \xrightarrow{(\cdot)^2}\cO_X^*\longrightarrow 1
\]
the obstruction to a square root of a line bundle is its first Chern
class modulo two. Indeed the exponential sequence maps to this sequence
by reduction modulo two on $\Z$ and by $u\mapsto\exp(\pi\ii u)$ in the
middle. The roots exist holomorphically and are algebraic by projectivity.
\end{proof}

The $D_i$ can now be disconnected. We use the full inverse image for
each label, so the arrangement upstairs in $\B$ is still exactly $\D$.
Put $U=X\sm\bigcup_iD_i$ and let $Q_X$ denote the group defined by
Definition~\ref{def:Q} for these curves.

\begin{lemma}\label{lem:exact}
There is a natural exact sequence
\begin{equation}\label{eq:exact}
         1\longrightarrow Q(\D)\longrightarrow Q_X
          \longrightarrow\pi_1(X)\longrightarrow 1 .
\end{equation}
\end{lemma}

\begin{proof}
The restriction $U(\D)\to U$ of the universal cover of $X$ is a
connected regular cover with group $\pi_1(X)$. Connectivity follows by
perturbing paths off the locally finite family of real codimension-two
disks. Each local relator in $U$ is nullhomotopic in $X$, so its normal
closure in $\pi_1(U)$ lies in the covering subgroup. Under the
identification of that subgroup with $\pi_1(U(\D))$, this normal
closure is generated by all the lifted local relators with arbitrary
basings. Indeed a path to a local model downstairs lifts to a path to
one of its copies, and conversely each such based path upstairs projects
to one downstairs. These are precisely the relators defining $Q(\D)$.
Quotienting the covering sequence gives \eqref{eq:exact}.
\end{proof}

\subsection{Separating the branches at a triple}

Blow up all triple points to obtain $\beta:T\to X$. Write $B_i$ for the
strict transform of $D_i$ and $A_p$ for the exceptional curve over a
triple $p$. Their union $\Delta$ is a simple normal crossings divisor,
and $T\sm\Delta=U$. For every $i$ we have
\[
                  \beta^*D_i=B_i+\sum_{p\in D_i} A_p ,
\]
where the sum runs over triple points on $D_i$.

Choose roots $L_i^{\otimes2}\simeq\cO_X(D_i)$ as in Lemma~\ref{lem:roots}.
Take simultaneously the square roots of the pulled-back defining
sections of all $D_i$ in the bundles $\beta^*L_i$, and normalize the
resulting finite cover of $T$. Denote it by $\pi:Z\to T$. Its group of
sign changes is
\[
                        F=\F_2^I
\]
with standard basis $e_i$. On $U$ the monodromy of a meridian of $D_i$
at a smooth point is $e_i$. Hence the cover over $U$ is connected with
deck group $F$. Equivalently $Z$ is the normalization of $T$ in this
connected cover. The label $\ell$ of a branch component means its
meridian image in $F$. By the multiplicities above these labels are
\begin{equation}\label{eq:labels}
          \ell(B_i)=e_i,\qquad
          \ell(A_p)=e_i+e_j+e_k\quad
          \text{if }p\text{ has type }\{i,j,k\}.
\end{equation}
The notation for $B_i$ applies to each of its components.

\begin{lemma}\label{lem:normalized}
The surface $Z$ is smooth and projective. Over a stratum where $d=1$
or $2$ branches meet, the stabilizer of a point is the span of their
labels. In suitable local coordinates the map is
\[
        (u_1,u_2)\longmapsto
    \begin{cases}
      (u_1^2,u_2) & (d=1),\\
      (u_1^2,u_2^2) & (d=2).
    \end{cases}
\]
The label of an axis negates
just its own coordinate.
\end{lemma}

\begin{proof}
At a crossing the two labels are independent. For strict transforms
they are different basis vectors, and at $A_p\cap B_i$ they are
$e_i+e_j+e_k$ and $e_i$. Over a small polydisk minus its branch axes
the fundamental group is $\Z^d$. The kernel of the local monodromy is
therefore $2\Z^d$. Each component of the cover there is given by
independent coordinate squarings. This model extends finitely across the
axes with normal source, so uniqueness of normalization identifies the
whole local cover. The image of local monodromy preserves one component
and acts by the indicated signs, while the remaining elements move it to
other components. This proves the stabilizer assertion. Finiteness over
the projective surface $T$ gives projectivity.
\end{proof}

The elements of $F$ that should contribute relations beyond squares form
the set
\begin{equation}\label{eq:select}
   \cS=\{e_i+e_j:\{i,j\}\in E_2\}\ \cup\
        \{e_i+e_j+e_k:\{i,j,k\}\in E_3\}.
\end{equation}
The distinction is local. For example above an equality point the
stabilizer contains $e_i,e_j$ and $e_i+e_j$. We want only the last
of these to contribute a relation. Taking a free auxiliary action would
discard all three. We next construct a factor which retains exactly
the specified elements.

\section{Prescribing stabilizers and filling meridians}\label{sec:filling}

\subsection{A complete intersection with prescribed fixed points}

\begin{lemma}\label{lem:aux}
Let $F$ be a nontrivial finite elementary abelian two-group and let
$\cS\subseteq F\sm\{0\}$. There exists a smooth simply connected
projective variety $Y$ with an $F$-action such that
\[
                     Y^g\ne\varnothing
            \quad\Longleftrightarrow\quad g\in\cS\qquad(0\ne g\in F).
\]
Each stabilizer has order at most two, and the fixed loci of nonidentity
elements have complex codimension at least two.
\end{lemma}

\begin{proof}
Write $h=|F|$. The idea is to cut projective space just past the
dimension of each eigenspace of a trace-zero involution. We give the
selected involutions positive trace, keeping every simultaneous
eigenspace for two independent involutions below the same threshold.

Choose an integer $M>\max\{|\cS|,6\}$. Form the complex representation
$V$ in which a sign character $\chi$ has multiplicity
\[
                     M+\sum_{s\in\cS}\chi(s).
\]
These multiplicities are positive. By character orthogonality the
dimension is $n=hM$ and for $g\ne0$
\[
                 \tr(g\mid V)=\sum_{\chi}\sum_{s\in\cS}\chi(g+s)
                 =\begin{cases}h&g\in\cS,\\0&g\notin\cS.\end{cases}
\]
Fix a character basis with homogeneous coordinates $y_1,\ldots,y_n$
on $\PP(V)$. Put $k=n/2$ and choose distinct complex numbers
$\alpha_1,\ldots,\alpha_n$. Define $Y$ by $k$ invariant quadrics
\begin{equation}\label{eq:quadrics}
             \sum_{\nu=1}^n\alpha_\nu^j y_\nu^2=0
                       \qquad(0\le j<k).
\end{equation}
Every $k$ columns of the coefficient matrix are independent by the
Vandermonde determinant. On a coordinate subspace with $m$ available
coordinates these quadrics therefore have empty intersection for
$m\le k$ and nonempty intersection of dimension $m-k-1$ for $m>k$.
Indeed coordinate squaring is a finite surjective map and the conditions
on the squares are linear. Every solution has at least $k+1$ nonzero
coordinates, so the Jacobian has full rank. The argument applies to
every initial sequence of the equations as well, with its own number
of rows. Thus the successive intersections are smooth and the last
has dimension $k-1\ge2$. The Lefschetz hyperplane theorem, applied
successively to these ample sections, gives connectedness and simple
connectivity.

A projective fixed point of $g$ lies in one of its two eigenspaces.
For $g\notin\cS$, $g\ne0$, both have vector dimension $k$, so both are
missed. For $g\in\cS$ the larger one has dimension $k+h/2$, giving a
fixed locus of dimension $h/2-1$ in $Y$. This has codimension at least
two. Finally, for a subgroup $A$ of order four, the eigenspace for a
character $\eta$ of $A$ has vector dimension
\[
           \frac14\sum_{g\in A}\eta(g)\tr(g\mid V)
              \le \frac{n+3h}{4}<k .
\]
All these eigenspaces are coordinate subspaces. A projective point fixed
by $A$ would have to lie in one of them. This excludes every stabilizer
of rank at least two.
\end{proof}

\subsection{The two fillings}

We give the calculation in a form that applies to any cover with the
local description of Lemma~\ref{lem:normalized}. It will be important to
know the homomorphism to the group of the base, as well as the abstract
group of the total space.

\begin{proposition}\label{prop:fill}
Let $F$ be as in Lemma~\ref{lem:aux}. Let $\pi:Z\to T$ be a connected
$F$-cover of a smooth connected projective
surface with simple normal crossings branch divisor $\Delta$, unramified
over $U=T\sm\Delta$, with the local coordinate squarings and independent
labels of Lemma~\ref{lem:normalized}. For any $\cS\subseteq F\sm\{0\}$
there is a smooth connected projective variety $M$ mapping to $T$
with fiber $Y$ over $U$, for $Y$ as in Lemma~\ref{lem:aux}.
Its fundamental group is the quotient of $\pi_1(U)$ by the normal closure of
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mu_D^2$ for every irreducible component $D$ of $\Delta$,
\item $\mu_D$ for every $D$ with $\ell(D)\in\cS$,
\item $\mu_{D,p}\mu_{D',p}$ at every crossing $p\in D\cap D'$ with
$\ell(D)+\ell(D')\in\cS$.
\end{enumerate}
Here $\mu_D$ is a meridian at a general point and the two meridians at $p$
have a common local basing. Under this identification the map to $\pi_1(T)$
is induced by $U\subset T$.
\end{proposition}

\begin{proof}
Put $V=Z\times Y$ with the diagonal $F$-action. Write $V^\circ$ for the
locus of trivial stabilizer and $V_U=\pi^{-1}(U)\times Y$. There will
be two inclusions of smooth open sets
\begin{equation}\label{eq:opens}
            V_U/F\ \subset\ V^\circ/F\ \subset\ M.
\end{equation}
Over $U$ the first space is a fiber bundle with fiber $Y$, trivialized
by the unramified cover $\pi^{-1}(U)$. Its projection induces an
isomorphism $\pi_1(V_U/F)\simeq\pi_1(U)$ because $Y$ is connected and
simply connected.

Recall the elementary topological fact used for each inclusion.
Filling a divisor in a smooth complex manifold induces a surjection
on fundamental groups whose kernel is normally generated by small
meridians about the smooth parts of the irreducible components.
Indeed paths can be made disjoint from the divisor. A nullhomotopy can
be made transverse to its smooth part and disjoint from the singular
set, of real codimension at least four in the manifold. Removing small
disks about the finitely many inverse images gives the required product
of conjugates. Conversely each meridian bounds a transverse disk after
filling.

\smallskip
\noindent\emph{First inclusion.}
The action on $V^\circ$ is free. At a general point over a branch
component $D$ the $Y$-coordinate has trivial stabilizer. A local chart
in $V^\circ$ is therefore also a chart in $V^\circ/F$ after shrinking.
The map to $T$ in the transverse coordinate is $u\mapsto u^2$. A
meridian of the divisor just added projects to $\mu_D^2$. Every $D$
occurs in this way, and these are all divisors added, since the
preimage of a crossing has complex codimension two. The first inclusion
therefore imposes exactly (i).

\smallskip
\noindent\emph{The smooth model.}
For $0\ne g\in F$ the fixed locus is $V^g=Z^g\times Y^g$. Distinct
nonidentity elements have disjoint fixed loci by Lemma~\ref{lem:aux}.
They are smooth by local linearization of finite actions and have
codimension at least two. For the linearization, work in product coordinates, using the root
coordinates on $Z$. On $Y$ average a chart centered at the fixed point
against the inverse tangent action of the stabilizer. The resulting equivariant chart has identity
differential there. Writing $u$ for the normal coordinates and $v$ for the coordinates
on the fixed locus, the stabilizer generator acts by
\[
                   (v,u)\longmapsto(v,-u).
\]
Blow up the disjoint union of all
nonempty $V^g$ to obtain $\widehat V$, and put $M=\widehat V/F$. On
the chart of the blowup with coordinates $v,u_1,u_2/u_1,\ldots,u_d/u_1$
only $u_1$ changes sign. Thus the quotient is smooth, with transverse
coordinate $u_1^2$ at the image of the exceptional divisor. Indeed only
the stabilizer acts on a sufficiently small neighborhood of its point
over the center, as the remaining translates are disjoint from it. The other
charts give the same conclusion. Projectivity follows from the
projectivity of the blowup and of the finite quotient. The map to $T$
descends from the projection to $Z$ followed by $\pi$, and the
complement of the exceptional images is $V^\circ/F$.

\smallskip
\noindent\emph{Second inclusion.}
We compute a meridian of each new exceptional image using a loop already
in $V_U/F$. Choose a component of $Z^g\times Y^g$ in the center.
The stabilizer of each of its points is $\{0,g\}$. We keep the
$Y^g$-coordinate fixed during the calculation. In the normal coordinates above, a half-turn
\begin{equation}\label{eq:half}
             u(\theta)=\epsilon e^{\ii\theta}\xi,\qquad
             0\le\theta\le\pi,\qquad \xi\ne0
\end{equation}
with the tangential coordinates constant closes in the quotient.
In the blowup its direction $[\xi]$ is fixed and the transverse quotient
coordinate makes one full positive turn. Thus it represents a meridian
of the exceptional image. We can choose $\xi$ entirely in the normal
directions contributed by $Z$.

There are exactly two possibilities for the component of $Z^g$.
At a general point above a branch curve $D$, the only nonidentity
element fixing the point is $g=\ell(D)$. Taking the half-turn in its one root
coordinate gives $\mu_D$ in $U$. At a crossing write the map as
$(u_1,u_2)\mapsto(u_1^2,u_2^2)$. Either $g$ changes one sign and its
fixed curve has already been treated, or it changes both signs and
the point is isolated in $Z^g$. In this case
$g=\ell(D)+\ell(D')$. Use $\xi=(1,1)$ in the two root coordinates in
\eqref{eq:half}. The projection winds once around each axis, giving
$\mu_{D,p}\mu_{D',p}$ in the local group $\Z^2$. In both cases the
loop stays over $U$. Changing access paths only conjugates its class.

Each listed center occurs precisely when $Y^g$ is nonempty, which is
the condition $g\in\cS$. The calculation covers every component, even
if $Y^g$ is disconnected or several components are permuted by $F$.
Thus the second inclusion adds exactly the normal relations (ii) and
(iii). Finally the map to $T$ on the first open set in \eqref{eq:opens}
is its bundle projection followed by $U\subset T$. Surjectivity on
fundamental groups for the two inclusions proves the compatibility.
\end{proof}

\subsection{Which words are filled?}\label{sub:words}

Apply Proposition~\ref{prop:fill} with \eqref{eq:labels} and
\eqref{eq:select}. For a strict transform $B_i$ the label $e_i$ is
never selected. For $A_p$ the triple label is always selected, so its
meridian is killed and its square becomes redundant. At a crossing of
two strict transforms the sum $e_i+e_j$ is selected precisely for an
equality pair. At $A_p\cap B_i$ for a triple $\{i,j,k\}$ the sum is
$e_j+e_k$, which is excluded since two ports of a triple are never
an equality pair. Table~\ref{tab:words} records the calculation.

\begin{table}[ht]
\centering
\caption{Additional relations after all meridian squares have been
imposed. At a crossing only the product test is displayed.}
\label{tab:words}
\begin{tabular}{@{}lll@{}}
\toprule
Locus & Label tested & Additional relation\\
\midrule
$B_i$ & $e_i$ & none\\
$A_p$ over $i,j,k$ & $e_i+e_j+e_k$ & $\mu_{A_p}=1$\\
$B_i\cap B_j$ & $e_i+e_j$ & $\mu_i\mu_j=1$ if $\{i,j\}\in E_2$\\
$A_p\cap B_i$ & $e_j+e_k$ & none\\
\bottomrule
\end{tabular}
\end{table}

Under $T\sm\Delta=U$ the meridian of $A_p$ is precisely the scalar
circle of Lemma~\ref{lem:local}. This identifies the quotient with
$Q_X$, including at double points where just two ports of a triple
occur. Consequently the composite $g:M\to T\xrightarrow{\beta}X$
gives
\begin{equation}\label{eq:realized}
       \pi_1(M)\simeq Q_X,\qquad
       g_*:Q_X\longrightarrow\pi_1(X)
       \ \text{equal to the map in \eqref{eq:exact}} .
\end{equation}

\section{The surface and its subgroups}\label{sec:end}

\subsection{Cutting down to a surface}

\begin{proof}[Proof of Theorem~\ref{thm:retract}]
For the given triangular presentation, construct the finite diagram
of Proposition~\ref{prop:diagram}. Choose the congruence level giving
Proposition~\ref{prop:retract}, then the common cover of
Lemma~\ref{lem:roots}. By \eqref{eq:exact} and \eqref{eq:realized} the
resulting morphism $g:M\to X$ has a surjective map on fundamental groups
with kernel $Q(\D)$. This kernel is generated by elements of order two. Indeed a loop in
$U(\D)$ bounds a disk in $\B$. By transversality and local finiteness
the bounding disk can be made to miss all intersections and cut the
curves transversely in finitely many points. Thus the loop is a product
of conjugates of meridians and their inverses, all of square one in
$Q(\D)$. The full inverse image of the curves is unchanged on passing
to the last unramified cover. Hence we have
\[
      P\xrightarrow{\ j\ } \ker g_*=Q(\D)
                   \xrightarrow{\ r\ }P,\qquad rj=\id_P .
\]

Write $d=\dim M-2=\dim Y>0$. Fix a very ample line bundle $A$ on $M$
and take a smooth complete intersection $S$ of $d$ general members
of $|A^{\otimes m}|$ for $m$ sufficiently large. Bertini and the
Lefschetz hyperplane theorem give smooth connected successive sections
and an isomorphism $\pi_1(S)\simeq\pi_1(M)$, since the last section
still has dimension two. By adjunction
\[
                K_S=(K_M\otimes A^{\otimes md})|_S
\]
is ample for large $m$. Each fiber over $U$ is projective of dimension
$d$ and therefore meets these $d$ hyperplanes in the embedding defined
by $A^{\otimes m}$, by the projective dimension theorem. Hence
$f=g|_S$ has closed image containing $U$ and is surjective. It is
generically finite by equality of dimensions. The fundamental group
isomorphism induced by inclusion identifies $\ker f_*$ with $\ker g_*$
and transports both maps of the splitting.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take Higman's universal finitely presented group $G$ \cite{Hig}.
Recall that one can enumerate all finite presentations on disjoint
alphabets and take their free product. This gives a countably generated
recursive presentation, to which one applies the embedding theorem in
its countable form \cite[Theorem~2.2]{Chi} to obtain $G$.
By Lemma~\ref{lem:slof} and Theorem~\ref{thm:retract} we have
\[
                 G\into P\into\ker f_*\ \le\ \pi_1(S).
\]
Composing with an embedding into $G$ realizes each finitely presented
group in this single kernel.
\end{proof}

\newpage
\subsection{Finitely generated subgroups and the word problem}
A recursive presentation here uses a finite or computably indexed list
of generators and a computably enumerable set of relations.

\begin{corollary}\label{cor:fg}
Fix the morphism $f:S\to X$ constructed in the proof of
Theorem~\ref{thm:main}. For a finitely generated group $H$ the following
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H$ embeds in a K\"ahler group.
\item $H$ admits a recursive presentation on finitely many generators.
\item $H$ embeds in $\ker f_*$.
\end{enumerate}
The same kernel contains every countably generated recursively presented
group.
\end{corollary}

\begin{proof}
Assume (i). The ambient K\"ahler group is finitely presented by
compactness. Fix words in its generators representing a finite generating
set of $H$. Enumerating proofs
of triviality after substitution, by dovetailing over all input words,
enumerates all the relations of $H$. This gives (i) $\Rightarrow$ (ii).
Higman's embedding theorem \cite{Hig} gives (ii) $\Rightarrow$ (iii)
since the construction places an entire universal finitely presented
group in the kernel. The projectivity of $S$ gives (iii) $\Rightarrow$ (i).
For the last assertion apply the countable form of the same embedding
theorem \cite[Theorem~2.2]{Chi}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:word}]
Fix a computably enumerable $K\subseteq\Z_{>0}$. Consider the group
\[
 R_K=\langle a,t\mid a^2=1,\ [a,t^n a t^{-n}]=1\ \ (n\in K)\rangle .
\]
To check exactly which commutators vanish, put
\[
 A_K=\langle a_j\ (j\in\Z)\mid a_j^2=1,\quad
                      [a_i,a_j]=1\ \ (|i-j|\in K)\rangle .
\]
The shift $a_j\mapsto a_{j+1}$ acts by automorphisms. We have
$R_K\simeq A_K\rtimes\langle t\rangle$ for this action of the infinite
cyclic group. The maps in the two directions are given by $a\mapsto a_0$
and $a_j\mapsto t^j a t^{-j}$, keeping $t$ fixed. The second map respects
the commutations by conjugating the defining relations of $R_K$.
For $n\ge1$ outside $K$, killing all letters except $a_0,a_n$ gives
a retraction onto $(\Z/2)*(\Z/2)$. Their commutator is a nonempty
reduced word. Thus $[a,t^n a t^{-n}]=1$ exactly for $n\in K$, and
$a$ has order two since sending $a$ to the generator of $\Z/2$ and
$t$ to the identity defines a homomorphism.

By Corollary~\ref{cor:fg} we may embed $R_K$ in $\ker f_*$. For a
complete $K$ fix words for the images of $a,t$ in any finite generating
set of $\pi_1(S)$. Substituting into the displayed commutator gives a
computable many-one reduction from $K$ to the word problem. The latter
is computably enumerable because $\pi_1(S)$ is finitely presented.
\end{proof}

\clearpage
\phantomsection

\end{document}